\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,graphicx,xcolor,booktabs,fancyhdr}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal,
pdfauthor={Mack Grenfell},
pdfsubject={Preprint v1. Research, proofs, code and manuscript by OpenAI Codex under the direction of Mack Grenfell.},
pdftitle={Counting cubic hypohamiltonian graphs of prescribed girth}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.8ex plus -1ex minus -.2ex}
{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{charcoal}}}
\makeatother

\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\wiring}{\hyperlink{wiring}{Figure~1}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\HH}{\mathcal H}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\tinylist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Counting cubic hypohamiltonian\\graphs of prescribed girth\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize Preprint v1, 20 December 2026}\par}
\endgroup\vspace{14pt}

\noindent A graph is \emph{hypohamiltonian} if it has no Hamiltonian cycle but
deleting any vertex leaves a Hamiltonian graph. Let $\HH(n,g)$ count isomorphism
classes of simple cubic hypohamiltonian graphs on $n$ vertices of girth
\emph{exactly} $g$. We take $n$ even and $g\ge4$ integral. Write
\[
           L=\log_2 n,\qquad H=2\lceil g/2\rceil .
\]
Unsubscripted logarithms are natural.

\begin{theorem}\label{main}
For each fixed $c>32/9$, uniformly for $n\ge c\,2^H$ as $n\to\infty$,
\[
                  \log\HH(n,g)=\tfrac n2\log n+O_c(n).
\]
For each fixed $c>8/9$, uniformly for $n\ge c\,2^H$ as $n\to\infty$,
\[
          \log\HH(n,g)\ge \tfrac n2\log n-\tfrac n4(\log\log n+\log\log\log n)-O_c(n).
\]
\end{theorem}
\noindent In particular both ranges give the same leading term as for all
cubic graphs. This comparison concerns logarithms. The proportion of cubic graphs
that are hypohamiltonian tends to zero.

\begin{theorem}\label{explicit}
We have $\HH(n,g)\ge1$ under either of the following hypotheses.
\begin{enumerate}\tinylist
\item[(i)] $L\ge64$ and $H\le L-2$.
\item[(ii)] $0<\eta\le1/8$, $L\ge 2^{21}/\eta^2$ and
$n\ge(8/9)(1+\eta)2^H$.
\end{enumerate}
\end{theorem}
\noindent For instance, at $n=2^{64}$ this gives every girth from $4$ to $62$.
Taking $\eta=1/8$ gives every girth up to the greatest even integer at most $L$ once
$L\ge2^{27}$. Smaller fixed $\eta$ allow even girths slightly above $L$ along
suitable sequences of orders. The explicit thresholds concern existence. The error
constants in Theorem~\ref{main} may depend on the slack in the respective hypotheses.
In particular, for $H\le L-2$ the first estimate holds with one absolute error
constant for all $n\ge2^{64}$. Indeed we can enlarge the constant over the finite
initial interval using Theorem~\ref{explicit}(i). This gives no numerical lower bound
beyond existence in that interval.

\subhead{Two ways of completing the graph}
Start with four bipartite graphs made of cycles and partial matchings. For the first
bound, put nearly all vertices on eight cycles and choose the remaining edges in
eight large matchings. The difficulty is to move a path end off such a cycle after a
deletion. For the wider range, spread the vertices over many more cycles. This leaves
fewer choices of matching, but permits longer exchanges to avoid short cycles. The
same four-piece construction enforces non-Hamiltonicity in both cases.
\newpage

\section{Counting and girth}\label{idea}
The construction of \cite[Theorem~1]{grenfell} gives existence for $4\le g\le
L-\log_2 L-24$ from $L=64$ onwards. The cost of building many layers of comparable
size is visible twice. Each has only about $n/L$ vertices available for avoiding
short cycles. Even if all the matchings between layers were available, their
factorials would give only $\tfrac n2\log(n/L)+O(n)$ in the logarithm.

Our two constructions address these costs differently. Both start with a ring of
cycles. Between successive cycles we match designated vertices. By subdividing some
cycle edges we can leave many vertices of degree two while choosing the matchings.
Walks through these layers grow strictly more slowly than in a cubic tree. We then
have to fill the remaining degrees without losing the spanning paths needed after
deletions.

For the first bound we put almost all the vertices in eight large cycles, two per
ring. We match across sets of linear size. To recover a spanning path after an
arbitrary deletion we rotate its ends along matching edges. A switching argument
forces an escape from the large cycle, even when a ball about the current endpoint
can be larger than the entire set of desired targets. This is the content of
Sections~\ref{large}--\ref{outside}.

For the second bound we keep the layer sizes comparable and match inserted vertices
across distant blocks. A deletion can force one such edge into a spanning path.
\sect{pads} shows how to use it. Near the limit of the girth estimate, exchanges of
two pairs can run out of choices. An estimate for even powers of the nonbacktracking
transition gives many longer exchanges in Sections~\ref{walk}--\ref{long}.
\sect{finite} gives a separate short-exchange proof of Theorem~\ref{explicit}(i).

\subhead{Related counts}
Skupie\'n \cite{sk} describes exponentially many hypohamiltonian snarks obtained by
iterated dot products. Our counts are for the wider cubic class and give no
corresponding bound for snarks. For fixed $0<\alpha<1$, Linial and Simkin
\cite[Theorems~1.1 and 1.2]{ls} obtain $(\Omega(n))^{3n/2}$ labelled cubic graphs of
girth at least $\alpha L$, retaining a Hamiltonian cycle. Dividing by $n!$ gives the
scale $\tfrac n2\log n-O(n)$ for the logarithm of the number of classes there. Here
we prescribe the exact girth, require non-Hamiltonicity and impose a spanning cycle
after every deletion.

\subhead{Proportions}
Robinson and Wormald \cite{rw} show that almost every labelled cubic graph is
Hamiltonian. The uniform labelled law has $\mathbb E|\operatorname{Aut} G|=1+o(1)$ by
\cite[Sections~2.7 and 3.1]{w}. Weighting this law by $|\operatorname{Aut}G|$ and
normalising produces the uniform law on classes and changes any invariant probability
by $o(1)$. The short-cycle limit \cite[Theorem~2.5]{w} gives each fixed girth
positive limiting probability. Thus the hypohamiltonian proportion tends to zero even
conditional on any fixed girth. These comparisons leave the conditional proportion
for growing girth undecided.

\section{Four bipartite pieces}\label{four}
A \emph{piece} is a simple bipartite graph with equal colour classes. The ports
$p_0,p_1$ have colour zero and $p_2,p_3$ colour one. They have degree two and all
other vertices have degree three. Write $ij$ for a path joining $p_i,p_j$. A piece is
\emph{flexible} if it admits
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item a spanning path between any two ports of opposite colours,
\item both $01\mid23$ and $02\mid13$ as pairs of disjoint paths covering the piece,
\item after deleting any vertex, a spanning path between the two ports of
the opposite colour.
\end{enumerate}
\begin{figure}[ht]\centering
\noindent\raisebox{.323\linewidth}[0pt][0pt]{\hypertarget{wiring}{}}%
\includegraphics[width=\linewidth]{wiring.pdf}
\par\smallskip
{\small\noindent\textbf{Figure 1.} A number $i$ marks port $p_i$ of the adjacent piece.
White denotes colour zero, dark colour one. The two trees share $B_0$ and $B_1$.
Each $D_h$ belongs to one half.\par}
\end{figure}
Take four disjoint flexible pieces in order $B_0,D_0,B_1,D_1$. In half $h$ the two
centres are adjacent. Centre $r$ has leaves $(r,0)$ and $(r,1)$ from left to right.
At $(r,c)$ join $D_h$ at colour $r\xor c\xor(1-h)$ and $B_c$ at colour $r\xor hc$,
where $\xor$ denotes addition modulo two. Explicitly, the two port numbers in
\wiring{} are
\[
 r+2(r\xor c\xor(1-h)),\qquad (1-c)h+cr+2(r\xor hc)
\]
respectively. In particular row $r$ uses $p_r,p_{r+2}$ of $D_h$. The graph is simple
and cubic.

\begin{lemma}\label{assembly}
The graph is hypohamiltonian. Even without flexibility it is non-Hamiltonian.
\end{lemma}
\begin{proof}
Summing degrees on the two sides of a piece shows that a spanning cycle uses equally
many attachments of each colour, one or two by connectivity. Contracting the pieces
leaves a connected selection of attachment and tree edges. In particular every vertex
after contraction has even selected degree.

Call a selected edge from a leaf to a $B$-piece an exit. Each half has two or four
exits by parity and connectedness. If the centre edge is selected, exactly one leaf
per row omits its edge to the centre and must use both remaining edges. With two
exits these are the exiting leaves. With four exits these two leaves are precisely
those using $D_h$. They must then have opposite $D_h$ colours, hence the same column.
The centres join the other two leaves, also in one column.

If the centre edge is absent, each leaf uses its centre and either $D_h$ or its exit.
Four exits would isolate $D_h$. Two exits in one row would isolate the other row with
$D_h$. We have proved that two exits are in opposite rows, while four never allow
passage from $B_0$ to $B_1$ within that half. To connect $B_0$ and $B_1$, one half
must therefore have two exits in different columns. Even degrees force the same in
the other half. Half zero sends different colours to the two $B$-pieces and half one
sends the same colour to both. Exactly one $B$-piece receives two edges of one
colour, contradicting balance.

\smallskip After a deletion, seek a connected selection with degree two at each
surviving tree vertex. At each intact piece take the same number of attachments of
each colour, one or two. At a damaged piece take both attachments of the colour
opposite to the deleted vertex and no others. Fill in allowed paths. If several
circuits result, two meet at a contracted four-edge piece by connectivity. Switching
to the other pairing joins them. Repeat until one circuit remains.

We use two selections in an intact half. \emph{Two exits} may be any opposite-row
pair in different columns. Use the centre edge, omit the centre links to the exiting
leaves and use all four $D_h$ edges. \emph{Four exits} use the centre edge and route
one column through the centres and the other through $D_h$. The first connects the
columns after contraction. The second joins the two exits in each column separately.

\emph{A deletion in $B_c$.} In each half take two exits, choosing the row in column
$c$ to give the required opposite colour there. The other column receives different
colours because the row changes within each half and exactly one column reverses its
colour rule between halves.

\emph{A deletion in $D_h$.} Use all four exits. Route the diagonal of the required
colour through $D_h$ and the other through the centres. Both routes join the columns.
Use four exits in the intact half. Each $B$-piece sees all four edges.

\emph{A centre or leaf deletion.} Choose two exits in different columns of the same
row in the damaged half. In the other half the two complementary colours at the
$B$-pieces specify opposite rows, so the intact two-exit selection works. For a
deleted centre use the exits in its row, both centre links in the other row, and all
four $D_h$ edges. For a deleted leaf $(r,c)$ use both exits in row $1-r$. Keep the
centre edge, the centre link to $(r,1-c)$ and that to $(1-r,c)$. The two leaves of
column $1-c$ use $D_h$, at opposite colours. These choices are connected after
contraction in every case.
\end{proof}

\section{Covering a ring of cycles}\label{ordinary}
A \emph{ring} $Q$ has a cyclic sequence of at least three layers with $m\ge5$ active
vertices of each colour per layer, indexed modulo $m$. An ordinary layer is the cycle
$L_i,R_i,L_{i+1},R_{i+1},\ldots$. We also allow subdivisions of $R_iL_{i+1}$ by an
even number of vertices. In a \emph{padded} layer each such edge is subdivided twice,
giving $R_i,l_i,r_i,L_{i+1}$. Vertices $L,l$ have colour zero, $R,r$ colour one. The
root layer is ordinary. An ordinary link matches all active $L$'s to all active $R$'s
of the next layer. The inserted vertices receive a further matching between colours,
specified later.
\begin{figure}[ht]\centering
\includegraphics[width=.98\linewidth]{layers.pdf}
\par\smallskip
{\small\noindent\textbf{Figure 2.} Two stretches of a layer cycle.
Solid stubs belong to ordinary links. Dashed stubs belong to the
matching of inserted vertices. White vertices have colour zero.\par}
\end{figure}

Each layer can carry $k$ disjoint paths from $k$ specified incoming $R$ vertices to
outgoing $L$ vertices, together covering the layer, for $1\le k\le m$. Cut all
$R_iL_i$ at the chosen indices, or all $R_iL_{i+1}$ there, using this second option
only in ordinary layers. These \emph{uniform cuts} preserve the set of indices or
shift it by one. The first rule sends each $R_i$ to the next selected $L$ in cyclic
order, with subdivisions immaterial. The second sends it to the $L$ one index after
the preceding selected index. Thus a permutation of \emph{sets} does not specify the
path correspondence.

A strip consists of consecutive layers with their outgoing links. It is
\emph{universal through size $K$} if for each $1\le k\le K$ it can take any ordered $k$ distinct inputs
to any ordered $k$ distinct outputs in the specified order using uniform cuts and
links. We take $K=3$ unless specified. Extra layers at either end preserve universality. Each fixed cut rule acts
bijectively on ordered inputs, since the output set determines the input set and the
paths determine the correspondence. Boundary links merely relabel positions.

\begin{lemma}\label{ring}
Suppose two disjoint universal strips avoid the root. Deleting $L_a,R_a$ in the root
gives the six intact covers of a flexible piece, and the required deletion paths for
all vertices in ordinary layers.
\end{lemma}
\begin{proof}
Write $p_0=L_{a+1}$ and $p_3=R_{a-1}$ in the root layer. Let $p_1$ be the previous
layer's $L$ matched to $R_a$, and $p_2$ the next layer's $R$ matched from $L_a$. Thus
$L$ has colour zero.

For the intact covers relabel the root layer so that $a=0$. The part left in it is
the path from $p_0=L_1$ to $p_3=R_{-1}$. All other layers together are universal. The
table gives any further cut in this path and the routes to take around the strip. A
route from $p_2$ starts at the neighbour of the deleted $L_0$. A route to $p_1$ stops
just before the deleted $R_0$. Thus we can use the ordinary strip routes and drop any
missing end edges.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Cover & Further cut & Routes around the strip\\
\midrule
$02$ & None & $p_2\to p_3$\\
$13$ & None & $p_0\to p_1$\\
$12$ & None & $p_2\to p_3,\quad p_0\to p_1$\\
$03$ & $R_1L_1$ & $L_1\to R_1$\\
$01\mid23$ & $R_1L_1$ & $p_2\to R_1,\quad L_1\to p_1$\\
$02\mid13$ & $R_1L_2$ & $p_2\to R_1,\quad L_2\to p_1$\\
\bottomrule
\end{tabular}
\end{center}
In the fourth row the cut isolates $L_1$, which the route reconnects through $R_1$.
In the last row the cut leaves paths $p_0$ to $R_1$ and $L_2$ to $p_3$, so the two
prescribed routes give precisely the required pairing.

Call $L_a,R_a$ the root pair. For a further deletion in the piece, delete that vertex
and the opposite-colour member of the root pair in $Q$. It suffices to find a
Hamiltonian cycle after these two deletions. The remaining root vertex has degree
two, and removing it gives the required spanning path. When both holes are in the
root layer, one or two paths remain there, each with opposite-colour ends. The
complementary strip closes them into one cycle.

For the remaining ordinary cases let $U$ run forward from the layer missing $R_i$ to
the layer missing $L_j$, and $V$ forward from the latter back to the former. Exclude
both damaged layers. An empty interval means just a link. One hole is in the fixed
root layer, so at most one of the two universal strips meets the other hole. Hence
$U$ or $V$ is universal.

\paragraph{When $U$ is universal.}
Use one path on $V$ with fixed uniform cuts. This gives a bijection from a starting
$L_q$ to the finishing $R_p$. Choose $q\notin\{j-1,j\}$ with $p\notin\{i,i+1\}$,
excluding at most four choices. In the layer missing $R_i$ cut $L_pR_p$, giving paths
with ends $(L_{i+1},L_p)$ and $(R_p,L_i)$. In the layer missing $L_j$ cut $R_qL_q$,
giving $(R_j,L_q)$ and $(R_q,R_{j-1})$. The path through $V$ thus completes a
connection from $L_i$ to $R_j$. Route $U$ from $(L_i,L_{i+1},L_p)$ to
$(R_q,R_j,R_{j-1})$ in that order. The result is one circuit.

\paragraph{When $V$ is universal.}
Use four paths through $U$ with fixed uniform cuts of the first kind. The index map
$\sigma$ of the links carries the input \emph{set} to the output set. Start with four
indices containing
\[
            \{i,i+1\}\cup\sigma^{-1}\{j-1,j\}.
\]
In the layer missing $R_i$ write $L_p,L_q$ for the extra two selected positions in
order from $L_{i+1}$ to $L_i$. Cutting $L_pR_p,L_qR_q$ pairs $L_{i+1}$ with $L_p$.
Cutting $R_{p-1}L_p,R_{q-1}L_q$ instead pairs $L_q$ with $L_i$. Each choice leaves
two paths from the other selected positions to two inputs from $V$.

At the far end write $R_r,R_s$ for the extra two positions in order from $R_j$ to
$R_{j-1}$. Cut $R_rL_r,R_sL_s$. This pairs $R_s$ with $R_{j-1}$ and leaves two paths
to $V$. Of the two starting pairs, choose one whose image under the \emph{actual path
bijection} through $U$ differs from this far pair. A closed component would require
equality of the two pairs, so there are just two paths with four ends at $V$. If both
paths go through, use the pairing through $V$ that joins them. If each has both ends
on one side, either pairing works.
\end{proof}

\section{Exact girth and the number of presentations}\label{exact}
Let $g'=g$ for $g\ge6$, and $g'=8$ otherwise. In each of the four rings we use an
even safety threshold $h\ge\max\{8,H\}$. Put $G=2\lfloor g'/2\rfloor$. We specify two
edges before completing any matching. All other choices must keep the graph simple
and create no new cycle of length below $h$. All widths used in the constructions
satisfy $m>2h$.

When the next layer after the root is ordinary, prescribe the edges from $L_0,L_1$ at
the root to $R_0,R_{(G-4)/2}$ in that layer. They give a cycle of length $G$ with the
short arcs of the two layers. If instead the next layer is padded, we will have
$G\ge8$. Set $e=1$ if $4\mid G$ and $e=2$ otherwise, and $q=(G-2-2e)/4$. Prescribe
the edges from $L_0,L_e$ to $R_0,R_q$, respectively. The short arcs have lengths $2e$
and $4q$, giving the same length $G$. Every complementary arc and every layer cycle
has length greater than $h$.

If $g'$ is even, delete the adjacent root pair at index two in the ordinary case and
three in the padded case, preserving the cycle. If $g'$ is odd, delete the root pair
at zero. This breaks the unique cycle below $g'$, leaving a path of length $g'-4$
between $p_0=L_1$ in the root and $p_2=R_0$ in the next layer. In both cases the
piece has girth at least $g'$. Any path between two ports closes through one or both
deleted vertices with at most three extra edges. Hence port distances are at least
$G-3\ge g'-4$.

Assuming flexibility, assemble by Lemma~\ref{assembly}. A cycle meeting the trees
must visit the pieces, as the trees are acyclic. With one maximal visit it must use
at least four further edges to return between distinct leaves of one tree. With
$j\ge2$ maximal visits there are at least $2j$ attachment edges, even if successive
visits share a leaf. The length is at least $j(g'-2)\ge g'$. Equality at the target
girth is witnessed in $D_0$ by the surviving cycle or by closing its $02$ path
through row zero with four more edges.

\paragraph{Girths four and five.}
Start all four pieces as for $g=8$. Modify only $D_0$, once for girth five and twice
for girth four. In each step let $u=p_0,w=p_1$. First take $v=p_3,z=p_2$. For the
second step take $v=p_2,z=p_3$ in the new numbering. Add vertices $x,y$ of colours
zero and one and the edges $xv,xy,yu$. The new port order is $(x,w,y,z)$.

For the spanning path from $x$ to $y$ use an old spanning path from $v$ to $u$. For
$x$ to $z$ start $xyu$ and for $y$ to $w$ start $yxv$. For $w$ to $z$ join the old
cover $uw\mid vz$ through $uyxv$. Deleting $x$ or $y$ needs just one old spanning
path and the surviving attachment. After an old deletion of colour zero, prepend
$yxv$ to the damaged path from $v$ to $z$, identifying the common end. Colour one is
symmetric.

For the new pairing $xw\mid yz$, extend the old $uz\mid wv$ by $xv,yu$. For $xy\mid
wz$, take the edge $xy$ and an old spanning path. Extending $uw\mid vz$ by $xv,yu$
also gives $xz\mid wy$. Thus $uz\mid wv$ is available at both steps. It is the
original $02\mid13$ at the first step. The extra $03\mid12$ obtained then supplies it
for the second.

After the first step the edge $xy$ closes through row zero to give a pentagon. Any
new internal cycle uses $uyxv$ and at least five old edges by the even case. The
second step joins the ends of the first $xy$ by a three-edge path, making a square.
Bipartiteness excludes internal triangles. All port distances are at least one, so
the preceding count of attachment edges applies in both cases.

\subhead{Order}
Write $r=\max(6-g,0)$ for the number of these operations. If $W_i$ is the number of
vertices of either colour in the $i$th ring before root removal, we require
\[
      \sum_{i=1}^4 W_i=S,\qquad S=n/2-2-r .
\]
Indeed the four pairs removed and the twelve tree vertices contribute a net four, and
the extra operations contribute $2r$.

\begin{lemma}\label{decode}
Fix the ordered layer specifications, including the widths and the positions of all
subdivisions. For $a$ layers in total, at most $n^{32}2^{3n/2}(2n)^a$ distinct arrays
of matching edges give the same isomorphism class. Also $\log\HH(n,g)\le(n/2)\log
n+O(n)$ whenever $\HH(n,g)>0$.
\end{lemma}
\begin{proof}
In a representative mark the twelve tree vertices, the at most four vertices added at
small girth, and the sixteen original ports in their slots. Remove trees and
additions and restore four named adjacent root pairs, using the recorded ports. This
gives $n-4-2r$ vertices. Colour each edge as cycle or matching. The cycle components
are then the layers. For each ordered layer choose an origin and direction. These
choices determine every coordinate and hence every matching entry, even between
different kinds of layers. This proves the multiplicity bound. Path witnesses have no
place in the arrays.

Pairing $3n$ labelled half-edges gives at most $(3n)^{3n/2}$ labelled graphs. A
connected cubic graph has at most $n6^n$ automorphisms by choosing a root image and
local neighbour permutations and propagating along a spanning tree. Hypohamiltonian
graphs are connected. Dividing by $n!/(n6^n)$ gives the claimed upper bound.
\end{proof}

\section{Counting matchings and routing strips}\label{switch}
Consider disjoint sets of $q$ vertices of degree two on opposite sides of a bipartite
graph made of layer cycles and a partial matching. Match the two sets to each other.
Each vertex has at most $f$ forbidden partners. A partial choice is \emph{safe} if
the graph remains simple and no new cycle of length below $h$ has been introduced.
Any planted cycle belongs to the base. Treat a repeated edge as a cycle of length
two.

\begin{lemma}\label{switches}
Let $D$ bound, from any unmatched endpoint, the number of candidates in the opposite
pool, matched or free, reachable by paths of odd length at most $h-3$ beginning and
ending with cycle edges, uniformly in all safe partial matchings. Put
$T=2D+2^{h/2}+2f$. If $T<q$, there are at least
\[
                   q!(1-T/q)^q                                      \tag{1}\label{eq1}
\]
safe allowed completions. For the uniform law on them, after any $s$ feasible pair
exposures, the probability of any further specified pair in either direction is at
most
\[
                       (q-T-s-1)^{-1}                                \tag{2}\label{eq2}
\]
when the denominator is positive.
\end{lemma}
\begin{proof}
Match the first $i$ left vertices in a fixed order and let $a$ be next. Tag one of
the $q-i$ unused right vertices $b$. Index $q$ disjoint sets by their right end $d$,
a singleton when unused and a pair $cd$ when used. For a singleton add $ad$. For a
pair replace $cd$ by $ad,cb$. At most $2f$ choices violate partner restrictions.

A short cycle using just one new edge needs a path of odd length at most $h-3$ from
$a$ to $d$ or from $b$ to $c$, after removing $cd$ if present. Count candidate
endpoints by nonbacktracking paths from $a,b$ in the graph before that removal. The
first and last edges of the relevant paths are layer edges, as the matching edges at
the ends are absent on those paths. Each possible endpoint excludes at most one pair.
A cycle with both new edges either needs an alternative old path from $c$ to $d$,
already of length at least $h-1$ by safety of the unprescribed $cd$, or uses old
paths from $a$ to $c$ and $b$ to $d$ totalling at most $h-4$. In the latter case one
has length at most $h/2-2$. Since $a,b$ have degree two, their two balls together
exclude fewer than $2^{h/2}$ pairs. So we lose at most $T$ choices overall.

The result determines $d$. For singleton preimages delete $ad$ and guess $b$ in at
most $q-i$ ways. Otherwise guess $c$ in $i$ ways and read its partner $b$. Each step
therefore multiplies the count by at least $(q-i)(q-T)/q$, proving \eqref{eq1}. For
\eqref{eq2}, remove the specified pair $ab$ from a completion containing it, and
switch with any eligible unexposed remaining pair. The two new partners of $a,b$
recover the swap and the source. The available choices are at least $q-T-s-1$. This
applies to adaptive queries provided the transcript reveals only pairs and
consequences of them.
\end{proof}

\subhead{Walk bounds}
One can always use $D=3\cdot 2^h$. A more useful bound follows from the first and
last steps. Define
\[
       C_1=2,\quad M_1=0,\qquad C_{j+1}=C_j+2M_j,\quad M_{j+1}=C_j,
       \qquad D_*=\sum_{\substack{1\le j\le h-3\\ j\text{ odd}}} C_j .
\]
The two sequences bound the numbers of nonbacktracking walks from one start taking a
cycle edge first and ending on a cycle edge or a matching edge, respectively. Thus
\[
             C_j=\tfrac23(2^j-(-1)^j).
\]
Consequently one may take
\[
                      D=D_*\le 2^h/9+O(h).                         \tag{3}\label{eq3}
\]
Indeed both endpoints of a prospective edge must use cycle edges in any alternative
path once the old pairs there have been removed. Counting walks before removal only
enlarges the bound. This reasoning also applies to candidate-dependent deletions
later on.

\begin{lemma}\label{mix}
Use a strip of width $m\ge10^4$. Suppose at $a$ transitions into ordinary layers the
fresh incoming link is sampled uniformly from safe allowed completions, with
\eqref{eq2} bounded by $\gamma/m$ after up to $2k$ exposures. Take
$(k,\gamma)=(3,1.1)$ or $(8,1.01)$. The probability of failure of universality
through size $k$ is at most $k m^{3k}(5/6)^a$.
\end{lemma}
\begin{proof}
Use just the first cut between these transitions. At a transition let $f_0,f_1$ be
the two actions on ordered tuples, $\rho=f_0^{-1}f_1$ and $\pi$ the fresh link. For a
fixed ordered $j$-tuple $X$ with $j\le k$ and any set $W$ of at most half the tuples,
expose $\pi X$. The probability of two cyclically consecutive indices is at most
$j(j-1)\gamma/m$. Otherwise the entries of $\rho\pi X$ are fresh since their set is
translated by one. Exposing their preimages therefore gives
\[
      \Pr(\pi^{-1}\rho\pi X\in W)\le k(k-1)\gamma/m+\gamma^k/2<2/3.
\]
All probabilities are conditional on the preceding links. For a fixed input let $s$
of $N$ tuples be reachable. The union of the two images increases the size by
$\Delta$, the number escaping this reachable set under the conjugate permutation.
Counting escapes from the smaller side gives $\mathbb E\Delta\ge\min(s,N-s)/3$. The
potential $(N-s)/s$ decreases by $N\Delta/(s(s+\Delta))\ge N\Delta/(2s^2)$, so its
conditional expectation contracts by at least a sixth. All intermediate fixed choices
preserve size. Summed over inputs and sizes the initial potential is at most
$km^{2k}$. Any failure contributes at least $m^{-k}$, proving the bound.
\end{proof}
We will expose links along each required strip in order. A prescribed link is
completed first and is never one of the random transitions. Unused links can be
completed later. Thus the hypotheses of the lemma only concern histories up to the
current transition, with no conditioning on future success.

\section{Two large cycles in each ring}\label{large}
We prove the first assertion of Theorem~\ref{main}. Fix $c>32/9$. Constants in this
construction may depend on $c$. Take $h$ greatest even with $c\,2^h\le n$, so $h\ge
H$ and $h=L+O_c(1)$. From now until \sect{pads} take $n$ sufficiently large. Set
\[
               w=\lceil n/L^2\rceil,\qquad b=\lceil200L\rceil .
\]
Use $w$ as the active width of each layer. Each ring has $12b$ units in cyclic order,
indexed from zero, each consisting of ten ordinary layers followed by one padded
layer. Call the inserted vertices of padded layers \emph{small}. The fifth ordinary
layer of unit zero is the root $B$. The fifth ordinary layers of units $4b,8b$ will
become the large cycles $Z_1,Z_2$. Assign each padded layer to the more distant of
those two units in cyclic unit distance, breaking ties toward $Z_1$. Each assigned
layer is at least $2b$ units from its own large cycle, and each cycle has $\Theta(b)$
assigned layers. Plant the two edges of \sect{exact}.

\subhead{Ordinary links}
Require the nearest $b$ complete units on each side of each large cycle, excluding
its own unit, to be universal for tuple sizes through eight. These four strips are
disjoint and avoid the prescribed link.

While forming ordinary links the small vertices have degree two. The number of
nonbacktracking walks of length at most $h$ from any point is $O(\lambda^h)$ for some
absolute $\lambda<2$. To see this, complete any missing ordinary links arbitrarily.
From any directed edge there is a nonbacktracking continuation meeting a degree-two
vertex in a bounded number of steps. At an active vertex take a layer step if the
preceding edge was a link. Otherwise take the available link. After each link take a
layer step then another link. Successive links then have the same direction, so
within eleven links one arrives at a padded layer, where one of the two layer steps
leads to an inserted vertex. A start already at a small vertex has just one
continuation. Thus among $2^{30}$ potential continuations of length 30 at least one
is missing, uniformly over directed edges. Iteration gives the assertion. This proves
$D=o(w)$ for the preliminary construction, even with the plant. Hence \eqref{eq1}
applies with $f=0$, and \eqref{eq2} on any unprescribed link is at most $1.01/w$
after at most sixteen exposures for all sufficiently large $n$. By Lemma~\ref{mix}
each failure probability is at most $8w^{24}(5/6)^{b-1}=o(1)$. Fix a successful array
of ordinary links.

\subhead{Orders and final matchings}
Take four rings. In each ring the preliminary half-order is $12b\,(10+2)w=144bw$,
counting the two inserted small vertices per gap in padded layers. Distribute the
integer
\[
                   n/2-2-r-4\cdot144bw
\]
as evenly as possible among the eight large cycles. A share of $z$ means $m=w+z$.
Since $bw=O(n/L)=o(n)$, each $m\sim n/16$. This realises every sufficiently large
even order. The order identity includes twelve tree vertices, eight removed roots and
$2r$ added vertices. Enlarge each $Z_i$ accordingly to length $2m_i$. Old active
pairs now occupy indices $\lfloor jm_i/w\rfloor,\ 0\le j<w$, in order on the
alternating cycle. This just inserts an even number of vertices between old pairs.
Call the active positions on a large cycle \emph{marked}. All other positions on it
are \emph{unmarked}. The subdivision cannot reduce girth and misses the plant. The
first cut at marked positions has exactly its old labelled correspondence. No second
cut on a large cycle is used.

Fix numbers $\beta,\theta$ such that
\[
          \frac{16}{9c}<\beta<\frac12,\qquad
          \frac{3\beta}{4(1-\beta)}<\theta<\frac34 .
\]
For each large cycle in turn form a single pool on each colour consisting of its
unmarked vertices and the small vertices assigned to it. Write $m=m_i$, $J$ for the
number of assigned small vertices per colour and $q=m-w+J$. We have $J=\Theta(n/L)$,
$q\sim m$, and $D_*\le\beta m$. In particular the two distance tests of
Lemma~\ref{switches}, all small vertices and any number of exposures bounded by a
fixed polynomial in $L$ together cost at most $(2\beta+o(1))m$ choices. This leaves a
lower bound $q!\exp(-O(q))$ in \eqref{eq1}, and an $O(1/m)$ conditional upper bound
in \eqref{eq2}. Use a uniform safe perfect matching as in Lemma~\ref{switches},
forbidding small-to-small pairs ($f=J$). Thus every small vertex is paired to an
unmarked vertex of its assigned large cycle by a \emph{jump}. All other new pairs are
chords in that cycle. These choices complete every degree to three. All distance
tests in the proof refer to the ambient graph, retaining the vertex to be deleted.
Edits and rotations of covering paths do not change the ambient graph. All bounds for
one pool are uniform over the earlier choices, including any matching already in the
other pool, which is fixed during the argument.

\subhead{What the large cycle must supply}

We now describe the local property required from these matchings. Suppose an
$R$-coloured vertex $x$ of a large cycle or of an assigned padded layer is deleted.
We also intend to delete an $L$ in the root later. For the moment work only in the
affected large cycle $Z$ and at up to two sites in padded layers.

\begin{itemize}\tinylist
\item If $x=R_i$ or $r_i$ in a padded layer, its two remaining cycle neighbours are the
small $l_i$ and an active $L_f$, with $f=i$ or $i+1$, respectively. Use the jump from
$l_i$ to an unmarked $R$ of $Z$. This hole constitutes one site, with fixed outgoing
index $f$.
\item A path end on $Z$ of colour $L$ using a jump to $r_t$ constitutes another site. Cut $r_tL_{t+1}$ there. Its fixed outgoing index is $t+1$.
\end{itemize}

If $x$ is on $Z$, only the second kind can occur. Sites may share a layer. We insist
that every cut exist and avoid the hole. Fixed indices in one layer must be distinct.
For a hole in a padded layer this excludes at most two possible $r_t$ targets in its
layer. Two sites of the second kind automatically satisfy the condition by
distinctness of matching partners.

\begin{lemma}\label{local}
With conditional probability $1-o(1)$, for \emph{every} such $x$ there is a
collection of disjoint paths covering the remaining $Z$, with some ends incident to
jumps as above and all other ends marked. Write $d$ for the total number of sites,
hence also the number of jumps used. Then $0\le d\le2$. We may arrange that
\begin{itemize}\tinylist
\item there are six ordinary $R$-ends and $8-d$ ordinary $L$-ends on $Z$,
\item no path in $Z$ joins two jumps, and
\item at least one path joins an ordinary $R$-end to an ordinary $L$-end.
\end{itemize}

The mirror assertion holds for a hole of colour $L$.
\end{lemma}
This is a path cover internal to $Z$, with the jumps designating incidences at its
ends. Ordinary ends are marked vertices using ordinary links in the final circuit. We
prove the lemma in the next two sections.

\section{Reaching a jump by rotations}\label{rotate}
For a hole on $Z$, the cycle minus the hole is a path with two free $L$-ends. For a
padded hole the jump from $l_i$ arrives at an unmarked $R$ of $Z$. Cut one of its two
cycle edges, leaving the arriving jump at one end of the resulting path and its
released $L$-neighbour free. Either choice is available. We try to move each free end
until it is marked or its matching pair is an admissible jump to a small vertex.

From a free unmarked $L$-end $a$, first orient its path from $a$ and any other path
from its lower-numbered end, using fixed vertex numbers. Then query its matching
partner. If the answer is an unmarked $R$-vertex $t$ interior to the same path, add
$at$ and remove the edge at $t$ toward $a$. This reverses a path segment and releases
a new free $L$-end. If $t$ is interior to a second path, add $at$ and remove the edge
at $t$ toward the first vertex of that orientation. This still gives two paths. We
call both operations rotations. On normal steps $t$ has both original cycle
neighbours. We specify the few exceptions below.

Throughout an attempt keep a protected list including the hole, all endpoints of
revealed matching edges, both neighbours of every revealed pivot, all sites of edits
to the original cycle and the current path ends. Call a fresh query \emph{near} if
its answer is a forbidden small target or is a pivot within cycle distance
\[
                        P=100\lceil m/w\rceil+100
\]
of a protected vertex on $Z$. Use the list just before the query. We may add the
reservations described in \sect{retry}. A near event interrupts an ordinary attempt.
Use one shared budget of near events for both starts at a deletion. In particular an
ordinary rotation that continues always has an intact pivot and releases a marked or
fresh end. The free end is allowed to be protected. For the following estimate the
total number of queries and protected vertices is at most $L^{C+8}$. Here $C\ge10$ is
a fixed constant chosen below. All tie-breaking uses fixed vertex orders and the
exposed history.

\begin{lemma}\label{block}
For some $C=C(c)\ge10$, at the start of an ordinary block after the compulsory
initial queries and the current reserved move, from any feasible history with a fresh
unmarked free end $a$, the chance to stop or encounter a near event within $k+1$
further fresh queries, $k=\lceil\log_2 L\rceil$, is at least $L^{-C}$. The history
records all already exposed pairs, also those of an abandoned attempt. Decisions up
to that point depend only on them. Thus the remaining law is uniform among consistent
safe matchings.
\end{lemma}
\begin{proof}
The challenge is that the set of possible small targets has only $J=o(m)$ vertices,
whereas a ball may have size proportional to $m$. We force a trajectory of $k$
rotations followed by an exit using switches. We control balls at increasing radii
during the trajectory.

Fix a source matching $M$ consistent with the history. We prescribe new pairs
\[
              a_{i-1}t_i\quad (1\le i\le k+1),\qquad a_0=a,
\]
where $t_1,\ldots,t_k$ are pivots on $Z$, $a_i$ the neighbour released at pivot
$t_i$, and $t_{k+1}$ an admissible small vertex. Each pair will use two previously
untouched, distinct original pairs of $M$. In the partial graph $G_i$ erase the two
old pairs at step $i$ and insert just the new prescribed pair, starting with the full
graph $G_0$ of $M$. Leave the displaced partners unmatched for now.

Let $S$ be all $J$ small targets of colour $R$, and let $r_i=h-3-2(k-i)$. For an
untouched vertex $v$ write $e(v)$ for its original matching edge in $M$. Untouched
means its original pair has not been used in any prescribed change. We maintain that
$a_i$ is untouched. Let $X_i$ be the number of untouched $s\in S$ within distance
$r_i$ of $a_i$ in
\[
                           G_i-\{e(a_i),e(s)\}.
\]
This is a separate test for each target, removing precisely the edges that would have
to go if that pair were forced next. If deletions coincide just remove the edge once.
Initially $X_0=O(2^h/4^k)=o(J)$, even ignoring both deletions.

At step $i\le k$, start with unmarked candidate pivots whose original matching pairs
are untouched and unexposed. Discard pivots $t$ within distance $h-3$ of $a_{i-1}$ in
$G_{i-1}-\{e(a_{i-1}),e(t)\}$. This costs at most $D_*$ candidates by the first and
last edge test of \sect{switch}. Avoid near events and marked vertices at the pivot
or either neighbour. Avoid already touched or exposed original pairs at any of these
three vertices, and the old pair of $a_{i-1}$. These additional exclusions cost
$O(w+L^{C+8}P+k)=o(m)$. The old matching cannot pair $t$ to either neighbour because
those edges are on the cycle. Thus the released neighbour $z(t)$ still has its
original pair available for the next step.

\subhead{Counting possible final steps of a short path}
For each remaining candidate $t$, let $Y(t)$ count untouched small targets $s$ at
distance at most $r_i$ from $z(t)$ in
\[
                 G_{i-1}-\{e(a_{i-1}),e(t),e(z(t)),e(s)\}.
\]
We claim
\[
                 \begin{aligned}\sum_t Y(t)
                  &\le J\left(2+\sum_{3\le j\le r_i,\ j\ \text{odd}}2^{j-1}\right)
                  \le J\big(\tfrac23\,2^{r_i}+2\big)
                  \\
                  &\le (3\beta/4)mJ\,4^{i-k}.\end{aligned}           \tag{4}\label{eq4}
\]
For the last inequality use $2^h/m\le 16/c+o(1)<9\beta$ with fixed slack and
$4^k=O(L^2)$. The saving comes from the last edge.

Freeze both path orientations before considering the candidates, using just one
orientation when there is only one path. For each fixed $s$, count paths in reverse
from $s$. The map $t\mapsto z(t)$ is injective since it takes predecessors in fixed
path orders, starting at the free end on its own path. At distance one there are at
most two choices. For an odd length $j\ge3$, count prefixes of length $j-1$ in the
common graph $G_{i-1}-e(s)$. There are at most $2^{j-1}$, since $s$ now has degree
two. Fix one such prefix ending at $u$. The last edge to $z(t)$ must be a cycle edge.
If the prefix arrived via a cycle edge, at most one such continuation is possible by
nonbacktracking. If it arrived via a matching edge, suppose both cycle neighbours of
$u$ could qualify. Each qualifying neighbour is next to its candidate pivot, which is
far on the cycle from every path edit and end. Thus $u$ lies on $Z$ in an intact
segment, with both its original cycle edges in the current covering path. One of
these neighbours is the predecessor of $u$ in that path's fixed order. Its candidate
pivot must be $u$ itself, by uniqueness of the successor. The incoming matching edge
at $u$ is then exactly $e(t)$, deleted in this candidate's test, a contradiction. So
at most one qualifying extension exists in all cases. This proves \eqref{eq4}.

Impose $Y(t)\le\theta J\,4^{i-k}$. This leaves at least
\[
        \big(1-\beta-3\beta/(4\theta)-o(1)\big)m
\]
pivots. Choose $t_i$ and simulate the rotation to determine $a_i=z(t_i)$. Insert the
forced edge after erasing the old pairs. It is safe by the pivot test and parity.

A shortest path counted by $X_i$ avoiding the new edge is charged to $Y(t_i)$. If it
uses that edge from $t_i$ to $a_{i-1}$, at least two steps are spent, leaving a path
counted by $X_{i-1}$ since $r_{i-1}=r_i-2$. The reverse crossing is impossible on a
shortest path since $a_i$ is already adjacent to $t_i$ in the ambient graph, even
after the path rotation cuts this cycle edge. All target deletions in the earlier
test are respected by the suffix, and the untouched set only shrinks. Hence
\[
                 X_i\le X_{i-1}+\theta J\,4^{i-k},\qquad
                 X_k\le (4\theta/3+o(1))J .
\]
Choose $t_{k+1}\in S$ outside this last test, excluding also forbidden small targets,
touched and exposed pairs and the old mate of $a_k$. At least $(1-4\theta/3-o(1))J$
choices remain. The final forced pair is safe by definition of $X_k$. The simulated
trajectory is the one that will be seen in any resulting completion, with no earlier
stop.

For each step write the erased pairs as $u x,y t$, with $ut$ the forced pair. Restore
all displaced vertices, in step order. For the current $y,x$ choose an untouched,
unexposed internal original pair $bd$ (both ends on $Z$), passing the two-pair tests
of Lemma~\ref{switches} with unmatched ends $y,x$ in the current graph. At least
$(1-2\beta-o(1))m$ choices remain by \eqref{eq3} and $J=o(m)$. Replace $bd$ by
$bx,yd$. This is the safe switch of Lemma~\ref{switches} and neither pair is
small-to-small. In particular $bd$ is still an original matching edge, so a short
alternative path between its ends is excluded by safety in the current partial graph.
The construction never changes a forced pair or any prior exposure.

Given the output and the history, read the forced trajectory by applying the
deterministic rules, then guess $y,b$ at each step, at most $q^{2(k+1)}$ choices in
total. Their new partners give $d,x$, so all the old pairs, including the selected
buffers, are recovered. Choose $\epsilon>0$ below all three positive fractions left
for pivots, targets and restoration pairs. Dividing the forward count by this inverse
bound gives conditional probability at least
\[
          \frac{(\epsilon m)^k(\epsilon J)(\epsilon m)^{k+1}}
               {q^{2(k+1)}}\ge L^{-C}
\]
for a sufficiently large fixed $C$, since $q/m=1+O(1/L)$ and $J/m=\Theta(1/L)$. There
is no circular choice here. The three limiting fractions hold for every fixed
polynomial history cap, so we choose $\epsilon$, then $C$, then the threshold on $n$.
\end{proof}

\section{One retry for each deletion}\label{retry}
The following details ensure that close encounters cost two rare answers before they
can spoil a deletion.

\subhead{Hole on $Z$}
Reserve the two starts and prefixes of length $\lfloor P/4\rfloor$ from them on the
initial path. Each prefix contains a marked pair edge strictly inside it and away
from its first and last two edges. Protect the prefixes. Query the matching partners
of both unmarked starts before moving either, protecting each answer and, for a
pivot, both its cycle neighbours. A small answer is an immediate exit. Charge a near
event for an initial pivot close to a protected site, but \emph{use} its ordinary
first move even if near. This is legal. Girth at least eight on the cycle and its
chords excludes an initial pivot equal to the hole or adjacent on the cycle to either
start. Two different initial pivots cannot share a cycle neighbour, since the two
chords, the two-edge path through the hole, and the common neighbour give a cycle of
length six (or a shorter violation). The two pairs of reserved neighbours therefore
do not interfere, even in the near case. Routine use of a reserved initial pivot is
not a new query.

Handle the starts in order. For a start not already stopped, make the ordinary
reserved move, then fresh rotations until an exit. If a second near event occurs
anywhere in this experiment, declare failure. If the \emph{first} near event is at a
noninitial fresh query, revert the current start's whole attempt, retaining every
exposure. Before that start's first move we had a single path with that start $e$ at
an end. Its original prefix is intact. Indeed all earlier pivots were far from both
prefixes, and the other start, if processed, was moved from the other end. The
reserved first pivot $t$ lies beyond a marked pair edge $b'd'$ in that prefix. Write
the path in order as
\[
                 e\ \cdots\ b'-d'\ \cdots\ t-z\ \cdots\ f .
\]
Cut $b'd'$, add $et$ and cut $tz$ \emph{away} from $e$. This gives one path from $b'$
to $d'$ and another from $z$ to $f$. The new start $z$ is the other reserved
neighbour. It is marked or has a fresh partner. Earlier clean steps could not use
this protected neighbour, and the failed query exposed a partner of a different
$L$-end. Its answer has colour $R$, so cannot be $z$. Resume with ordinary moves on
the two paths. If the other original start is pending its reserved pivot still has
its two original neighbours. Use the two-path rule if that pivot is now on the other
path. No second split is needed.

\subhead{Padded hole}
First expose $l_i$'s jump into $Z$. Protect its arrival and both neighbours. Start by
releasing one neighbour and on a first near event retry from the other, reverting the
entire attempt but retaining the exposures. There is no split. Once again the
alternative is marked or fresh because the two neighbours are different and the
failed answer is an $R$. An inadmissible jump answer counts as near. There are at
most two forbidden small targets. With this convention any two sites in a layer give
distinct fixed indices and all the prescribed local cuts exist.

\subhead{Probability}
For each attempt after any reserved move allow $\lceil L^{C+2}\rceil$ blocks. The
chance of exhausting them without an exit or near event is at most $e^{-L^2}$ by
\sect{rotate}, including after a retry. There are at most three attempts per
deletion. The experiment uses at most $K=O(L^{C+2}\log L)$ queries. The list has size
$O(K+P)$. At each fresh query \eqref{eq2} bounds the conditional chance of a near
event by $O((K+P)P/m)$. This includes initial queries, with the padded arrival simply
accepted. Condition successively at any two query times, padding by null steps at the
end. The failure probability per deletion is at most
\[
         3e^{-L^2}+O\big(K^2 (K+P)^2P^2/m^2\big)=o(1/n).
\]
This uses $P=O(L^2)$, and all the history bounds of \sect{rotate} hold for
sufficiently large $n$. Each deletion experiment uses the original uniform law,
conditioning only on its own transcript. A union bound suffices over the vertices of
$Z$ and all assigned padded layers. The same argument works with colours reversed and
indices reversed around the rings. In those coordinates the active index $i$ becomes
$-i$, and the inserted index $i$ becomes $-i-1$. The near-uniform spacing of the
active pairs is preserved, with reflected floors becoming ceilings.

\subhead{Adding ordinary ends}
Before further cuts there is one path, or two after a split. Every end is marked or
incident with a jump. If two jump ends belong to one path, we need an intact marked
pair edge between them. With one path this follows from the number of untouched
edges. In the split case all initial and subsequently used pivots were far at their
first exposure, apart from the single failed query whose edge was discarded. In
particular the two initial pivots, if present, were far from the reserved prefixes
and from each other. The free end $z$ after splitting has an intact original cycle
arc of length at least $\lfloor P/3\rfloor$ leaving it away from $t$. The same holds
immediately after each further rotation, since its pivot is far from earlier changed
sites. This applies also to a pending reserved move, as all subsequent fresh pivots
avoided its protected neighbourhood. Future rotations cannot cut this arc while that
endpoint stays fixed, since its location is protected. Thus a path with two jump ends
after a split contains such an intact arc at least at the end finished on or after
the retry. It contains a marked pair away from the ends. Cut one such pair to
separate the jump ends if needed.

Each additional cut at an intact marked pair creates one ordinary end of each colour.
There is at most one ordinary $R$-end initially (from the split), since the arrival
in the padded-hole case is a jump end. Bring the ordinary $R$-count to six, avoiding
the existing ends. Make at least two of these cuts on the same long unaltered cycle
segment, with no cut between them, ensuring an ordinary $R$-to-$L$ path. This is
possible because all changes so far have disturbed only polynomially many cycle edges
in $L$, whereas $w$ is larger than every such polynomial. The ordinary $L$-count is
$8-d$. In the large-hole case two $L$-starts remained of that colour, $d$ of them
using jumps. In the padded-hole case one jump arrived and $d-1$ of the single free
$L$-end used a jump. This proves Lemma~\ref{local}.

\section{Closing the cover outside the large cycle}\label{outside}
It remains to treat a hole off the ordinary layers in the two-deletion problem of
Lemma~\ref{ring}. Consider now a nonordinary hole. Reverse the layer direction and
interchange colours if necessary, so the hole is of colour $R$ and the root lacks
$L_j$. Apply Lemma~\ref{local} at the relevant large cycle $Z$. In layer order
starting just after $Z$, reserve universal strips adjacent to both ends of the
remaining linear sequence. Indeed the nearest $b$ whole units on each side contain no
assigned site, no root and no other large cycle. Extend to $Z$ by fixed cuts on the
partial units. The strips are universal also in reverse, by reversing their paths.
Between these two strips lies a linear sequence containing the root, zero to two
sites and otherwise intact layers. We show how to route here. The input to this
sequence has size $8-d$ and the output size six. Both their index sets can be chosen
freely because of the two strips. The labels of the paths at these boundaries will be
assigned last.

At every intact layer the first cut transports the index \emph{set} unchanged before
applying the outgoing link. At an ordinary layer the second cut may instead shift it
by one. We do not assume that the actual path correspondence is this set permutation.

\subhead{Site layers}
Carry out the cuts of \sect{large}, including the removal of any padded hole. For
incoming ordinary indices $I$, use the cuts $L_iR_i$ for $i\in I$. The only
restriction is that $I$ avoid the fixed index set $F$ of the sites in that layer. The
set of ordinary outputs is $I\cup F$, increasing size by the number of sites. This
holds also for two sites in one layer. For a missing $R_i$ the forbidden index $i$
accounts for its missing input. For a missing $r_i$ the fixed output at $i+1$
accounts for the other neighbour. In the case of a cut $r_tL_{t+1}$ the output at
$t+1$ is fixed. These edges and vertices are all distinct as required by
\sect{large}. No two ordinary inputs are joined by a local path. In forward cycle
order every ordinary input starts just after an $L_iR_i$ cut, and no ordinary input
is a final end of a segment. The statement holds even if a segment ends at a jump. A
path here may join two jumps. For example, a missing $R_i$ and a cut at $r_iL_{i+1}$
can leave the path $l_ir_i$. The restriction in Lemma~\ref{local} concerns only $Z$.

\subhead{Root}
Suppose $u$ sites precede $B$ and $v=d-u$ follow. It takes $s=8-v\ge6$ inputs and
must give $s-2$ outputs. The two required inputs are $R_j,R_{j-1}$. In path order on
the damaged root list the $s$ input indices as
\[
                      j,\ p_1,\ldots,p_{s-2},\ j-1 .
\]
We may choose \emph{any consecutive pair in this list} to be joined, with every other
input joined to an output. For the pair in positions $a,a+1$ (positions start at
zero), cut $L_{p_i}R_{p_i}$ for $1\le i\le a$ and $R_{p_i}L_{p_i+1}$ for $a<i\le
s-2$. This cuts before each earlier auxiliary input and after each later one. The
consecutive pair lies on the unique input-to-input segment. All other segments go
through, and the output from each auxiliary cut has index $p_i$ or $p_i+1$. The cuts
are disjoint, since the orientations change only from before to after in path order.

\subhead{Consistent choices of index sets}
Fix the ordinary cut rules and hence the permutations of sets on intact runs, subject
to the following choices. Between any two distinct padded layers there are at least
two intact ordinary layers unless the root intervenes, and there are at least two
between the root and the closest padded layer on either side. If two sites occur in
distinct layers on the same side of the root, choose a shift between them so the
first injected index does not arrive at the second fixed index. A single available
ordinary layer suffices, as the two choices give distinct final indices under the
remaining fixed permutations. In a common layer the fixed indices are already
distinct.

Consequently the $u$ injections before the root prescribe $u$ distinct required input
indices there. To supply all earlier layers, it suffices for the root input set to
contain these indices. Work backwards using the fixed permutations, removing each
injection at its layer. Similarly the $v$ injections after the root forbid $v$
distinct root \emph{output} indices, found by taking inverse images under the
intervening set permutations. Avoiding these is sufficient by forward propagation.
When $u=v=1$, let $p$ be the single required index transported from before the root.
Choose ordinary cuts between the root and the later site so the forbidden output is
neither $p$ nor $p+1$. Two intact ordinary layers suffice. In reverse, a set of
possible positions $A$ goes through a permutation and then the choice of shift gives
$A\cup(A-1)$ in the permuted coordinates. This increases size by at least one unless
already full. There are at least three possible inverse images.

Now include $j,j-1$ and all earlier required indices in the root set, with overlaps
counted once. Fill to $s$ distinct indices, excluding for each additional $p_i$ both
possibilities that $p_i$ or $p_i+1$ is forbidden. At most four labels are excluded
and $w$ is large. Already required auxiliary indices obey this rule by the preceding
mixed case or because there are no later sites. Hence \emph{every} consecutive root
pairing remains available. The earlier and later parts of the sequence are now
feasible. The largest ordinary path count is eight.

\subhead{Connectivity}
Temporarily regard all jump ends and both strip boundaries as loose terminals. Before
the root, no layer pairs two ordinary inputs. Starting at the first boundary this
precludes a circuit, by adding layers in order. The existing paths may pair some of
the arriving root inputs to each other, giving a partial matching on those inputs. Of
the first two consecutive pairs in the root list at least one is absent from this
matching, since they meet. Use such a pair. This cannot close a circuit, and the
later layers again have no input-to-input pair. Thus the middle part consists
entirely of paths.

On $Z$ no path joins two jumps. Therefore connecting the jumps still cannot create a
circuit disjoint from the two boundary strips. Now use any bijections across the two
strips, giving covering circuits. Some circuit meets both strips, by the ordinary
through path on $Z$. If two circuits use the same strip, interchange two destinations
there, one from each circuit, and realise the new bijection with a fresh spanning
cover of the strip. This joins those circuits and does not affect the other pairings.
Continue until there is one circuit. This proves flexibility after deleting the
chosen root pair. All paths used span their respective layers and no unused jumps or
chords need to be traversed.

\subhead{Counting the arrays}
There are eight final pools. For every fixed previous history Lemma~\ref{local} and
\eqref{eq1} give at least $q!\exp(-O(q))$ successful choices in the current pool,
using \eqref{eq3} and $J=o(m)$. Success depends only on available edges of this pool,
the layer cycles and the already fixed ordinary links. Later choices leave it intact.
Thus the logarithm of the number of arrays is at least
\[
            \sum q\log q-O(n)=\tfrac n2\log n-O(n).
\]
Indeed $q\sim n/16$ and $\sum q=n/2-2-r-528bw$, since the ordinary links use
$4\cdot12b\cdot11w$ vertices of each colour. We need only one successful array of
ordinary links and $bw=O(n/L)$. There are $O(L)$ layers. Lemma~\ref{decode} therefore
costs $O(n)$ in the logarithm and completes the proof of the first assertion of
Theorem~\ref{main}.

\begin{corollary}\label{piece}
Fix $\alpha>8/9$. For sufficiently large even $s$, uniformly for $g\ge6$ and
$s\ge\alpha\,2^H$, there are at least $\exp((s/2)\log s-O_\alpha(s))$ nonisomorphic
flexible pieces of order $s$ with girth at least $g$ and all port distances at least
$g-4$. For even $g$ they have girth $g$. For odd $g$ they have a $02$ path of length
$g-4$.
\end{corollary}
\begin{proof}
Use one ring with the parameters above at scale $n=4s+8$ and $c=4\alpha$. Distribute
$s/2+1-144bw$ as evenly as possible over its two large cycles. This gives $m\sim s/4$
as required and exactly $s$ vertices after removal. The two final pools have combined
size $s/2+1-132bw$. The same estimates apply, and the decoding argument needs only
the four port names, one restored pair, the edge colouring and the ordered cycles.
Thus it costs $O(s)$ in the logarithm even when the ports are forgotten.
\end{proof}

\section{Routing with one jump}\label{pads}
For the wider range of girths we use no enlarged cycles. A unit now consists of one
ordinary layer followed by $d\ge1$ padded layers. Form a cyclic list of at least four
blocks of whole units, optionally prepending one or two more ordinary layers to block
zero. The first layer of block zero is the root. Require every block, omitting the
root if present, to be universal through size three. Match the inserted $l$'s to the
inserted $r$'s by \emph{jumps}. The block rule requires the two ends to be in
different, nonadjacent blocks.

\begin{lemma}\label{junction}
Deleting any adjacent pair $L_a,R_a$ from the root gives a flexible piece.
\end{lemma}
\begin{proof}
By Lemma~\ref{ring} it remains to treat a hole in a padded layer.

Call this hole $x$. Reverse direction and interchange colours if needed, so $x$ is an
$R$ or $r$ and the other hole is an $L_j$ of the root. This symmetry takes active
index $i$ to $-i$, inserted index $i$ to $-i-1$, with colours swapped. Both ordinary
rules reverse to allowed rules and the padded first rule reverses to itself.
Universality thus reverses, with boundary links moved to the other end. The argument
needs the same distinguished sets of layers in reverse order, omitting the root. In
particular the part of block zero outside the root is now at the end.

Exactly one neighbour of $x$ on its layer cycle is inserted, say $l_s$, the other is
an active $L_f$. Use the jump from $l_s$ to some $r_t$, and no other jump. There are
three special layers. Starting at the root $B$, call the other two $P,Q$ in the order
encountered, irrespective of which has the hole. Use the following numbers of
ordinary paths across the three intervals, excluding the special layers.
\[
                     B\xrightarrow{1}P\xrightarrow{2}Q\xrightarrow{3}B .
\]
An empty interval means a link. The middle interval contains a whole universal block.
At least one of the other two intervals also contains such a block. Indeed the blocks
of $P,Q$ are separated by at least one intervening block in both directions. On the
arc through the root, if the only intervening block is zero and neither endpoint lies
in it, its entire nonroot part is on one side of the root. If an endpoint is in block
zero, some other intervening block occurs. This argument holds after reversal too.

Here are the cuts and the resulting connections. Each endpoint at a special layer is
an incidence of an ordinary path or of the chosen jump.
\begin{itemize}\tinylist
\item In the layer with the hole use the two exposed neighbours and cut $L_iR_i$ at $s'$
distinct auxiliary indices other than $f$, where $s'=1$ at $P$ and $s'=2$ at $Q$. If
$x=R_i$ then $f=i$, so no cut hits the hole. This gives $s'$ ordinary inputs, $s'+1$
ordinary outputs (one fixed at $f$), and a jump endpoint.
\item In the layer receiving the jump cut $r_tL_{t+1}$, fixing output $f=t+1$, and cut
$L_iR_i$ at $s'$ distinct indices other than $f$. This gives exactly the same counts.
\item In either of these layers there are two possible patterns. The jump end is paired with
an ordinary output, or two ordinary outputs are paired together and the jump end is
paired with an ordinary input. All other paths go from ordinary inputs to ordinary
outputs. To see it, read the path before the auxiliary cuts in cycle order. Its two
ends are the jump end and the fixed output in some order. For a missing $R_i$ the
jump is the initial end, for a missing $r_i$ it is the final end. The receiving layer
has the jump at the final end. The cuts are all in the order $L_i,R_i$, so the first
end goes to the first auxiliary output, the last auxiliary input to the last end, and
all intervening paths go through. In particular at least one ordinary input goes
through at $Q$.
\item In $B$ the two exposed inputs are $R_j,R_{j-1}$. For any third input $R_p$
distinct from these, cut either $L_pR_p$ or $R_pL_{p+1}$. One fixed input goes to the
sole output, the other to $R_p$. The choice interchanges which fixed input goes
through.
\end{itemize}

Distinguish one output $q_0$ at $Q$. If two outputs are paired there, take the third.
Otherwise take the output paired with the jump. Choose the through input at the root
to avoid the image of $q_0$. There are two cases.

\begin{enumerate}\tinylist
\item If the three-path interval is universal, take first-rule cuts on the one-path interval.
Choose the first root cut at a free index $p$ so that the arriving input at $P$
avoids its fixed output index. At most three indices are excluded, by bijectivity.
Choose any two legal auxiliary indices at $Q$. The three-path interval can send
either of the two other outputs to the through input at the root.
\item Otherwise use first-rule cuts on the three-path interval. Its map of \emph{sets} is a
fixed index permutation, even though its path correspondence can differ. Choose the
three output indices at $Q$ to include its fixed index and the inverse images of both
fixed root inputs, filling to three if needed. The other two output indices at $Q$
serve as its auxiliary indices. Now inspect the \emph{actual path correspondence} to
the root. The two choices for the root through input allow us to avoid the image of
$q_0$. Take any legal auxiliary index at $P$, since the one-path interval is
universal.

\end{enumerate}
Trace back from the sole input at $P$ through the root. If two outputs are paired at
$Q$, this trace uses the paired outputs, then the pair at the root, then $q_0$,
ending at an ordinary input of $Q$. The jump leads to its other input. If no outputs
are paired there, the trace goes directly to one ordinary input, and the jump reaches
the other via the root pair. Either way all paths outside $P$ and the middle interval
have been accounted for, with no closed component. The two local paths in $P$ now
either both go through to the middle interval, or one joins its two starts and the
other joins its two finishes. In the first case choose the bijection across the
universal middle interval joining the two paths into one circuit. In the second case
either bijection works.

\end{proof}

\subhead{Rounding the widths}
In both remaining constructions we use two rings of each of two types. Their
half-orders are $tm$ with coprime coefficients $t=A,C$, $A<C$. Start each width at
$\lfloor S/(4t)\rfloor-C$. The remainder $S-\sum tm$ is at least $AC$. Choose $0\le
x<C$ so that $Ax$ represents the remainder modulo $C$. The rest is a nonnegative
multiple $Cy$. Increase one width of each type by $x,y$, respectively. This realises
exactly $S$ with every width at least $n/(8t)-C-2$. All starting widths below are
positive.

\section{An even-power estimate for directed edges}\label{walk}
With many jumps in place, the forbidden partners of a left vertex and of a right
vertex together may cover the matching. We need a lower bound on the number of
exchanges across a cut. It will come from a quadratic inequality which needs no
hypothesis on the spectral gap.

\begin{lemma}\label{even}
Consider any cubic multigraph without loops, distinguishing edge occurrences. Use
counting inner product on the real functions of directed edges. Write $R$ for
reversal, $Q$ for the orthogonal projection subtracting the mean on each triple with
common tail, and $C=I-3Q/2$. Thus $C$ averages over the other two edges in the
triple. The nonbacktracking operator on functions is $P=RC$, and $P^*=CR$. It is a
contraction. For every integer $k\ge0$ and real $f$,
\[
            \langle f,P^{2k} f\rangle\ge -\frac{42}{k+1}\|f\|^2.       \tag{5}\label{eq5}
\]
\end{lemma}
\begin{proof} Write $Q'=RQR$ and $C'=RCR$. The identities $I-P^*P=3Q/4$ and $I-PP^*=3Q'/4$ give
\[
 \sum_{i\ge0}\|QP^i x\|^2\le\tfrac43\|x\|^2,\qquad
 \sum_{i\ge0}\|Q'(P^*)^i y\|^2\le\tfrac43\|y\|^2 .
\]
Set $D=I-P^2=\tfrac32(Q+Q'C)$. For $a=P^i x$, $b=(P^*)^{k-i}y$ the quantity $\langle
b,Da\rangle=\langle y,DP^k x\rangle$ is independent of $i$. Its absolute value is at
most
\[
   \tfrac32\left[(\|Q'P^*b\|+\tfrac32\|Q'b\|)\|Qa\|
                          +\|Q'b\|\|QPa\|\right].
\]
Indeed $\|Q'C a\|=\|QP a\|$, and $\|Q b\|\le\|QC'b\|+\tfrac32\|Q'b\|=\|Q'P^*
b\|+\tfrac32\|Q'b\|$. Sum over $0\le i\le k$ and use Cauchy--Schwarz on each product.
This yields $\|DP^k\|\le7/(k+1)$.

For $z=P^k x$ we have
\[
  \tfrac34\|Qz\|^2\le\|z\|^2-\|P^2z\|^2\le 2\|x\|\|Dz\|.
\]
Thus $\|Q P^k\|^2\le 56/(3(k+1))$. Since $CP=P^*C$, the difference $(P^*)^k-P^k$
equals $(P^*)^k(I-C)-(I-C)P^k$ and has norm at most $3\|Q P^k\|$. Apply $4\langle
u,v\rangle=\|u+v\|^2-\|u-v\|^2$ to $u=(P^*)^k f, v=P^k f$ to obtain \eqref{eq5}.
\end{proof}
If the graph is bipartite with $W$ vertices per colour, and $X$ consists of edges
oriented from the second colour to the first, then
\[
 \langle 1_X,P^{2k}1_X\rangle
 \ge \frac{|X|^2}{3W}-\frac{42|X|}{k+1}.                       \tag{6}\label{eq6}
\]
Subtract the mean on those $3W$ directed edges and apply \eqref{eq5}. That
orientation class is invariant under two steps and the uniform measure is stationary
there.

\section{A matching across distant blocks}\label{long}
We prove Theorem~\ref{explicit}(ii) and the second bound of Theorem~\ref{main}.
Assume the hypotheses of Theorem~\ref{explicit}(ii). Take $h$ greatest even with
$n\ge(8/9)(1+\eta)2^h$, so $h\ge H$ and $L-2<h\le L+1$. Define
\[
\begin{aligned}
 \delta&=\eta^2/4096,&s&=\lceil\log_2(1/\delta)\rceil,&K&=5s+2,\\
 B&=2^{s+2},&b&=\lceil42L\rceil,&w&=Bb,\\
 d&=2^{K+s+6}\lceil\log_2 L\rceil.
\end{aligned}
\]
Take $B$ blocks of $b$ units with $d$ padded layers per unit. Use $e=1$ or $2$ extra
ordinary layers as in \sect{pads}, so the first two layers are ordinary. Plant as in
\sect{exact}. In each ring put
\[
 t=(2d+1)w+e,\qquad W=tm,\qquad J=dwm .
\]
The two coefficients are consecutive. Apply the rounding of \sect{pads}. We have
\[
  m\ge (1-\delta)n/(8t),\qquad
  J/(3W)\ge(1-\delta)/6,\qquad
  J\ge(1-2\delta)n/16\ge 2^h/32 .                                  \tag{7}\label{eq7}
\]
Indeed $L\ge2^{27}$, $\delta L\ge512$, $2^s\le L$ and $t\le L^{10}$, using
$3\cdot43\cdot2^{10}\lceil\log_2 L\rceil+2<L^2$. Thus $8C(C+2)<\delta 2^L$ for the
larger coefficient $C$. In fact $2J/W=1-(w+e)/t\ge1-\delta$ by $d\ge2/\delta$ and
$w\ge2$. This gives the remaining bounds by the hypothesis on $h$.

\subhead{Ordinary links}
Before jumps are added there are at most three consecutive ordinary layers. Complete
the ordinary links arbitrarily for this estimate. From every directed edge there are
at most 255 nonbacktracking continuations in eight steps. Indeed from an ordinary
layer take a link as soon as possible, continuing in the same layer direction after
each crossing by taking one internal step. At most three crossings and six steps
reach a padded layer. The next step can hit an inserted vertex, giving a missing
branch by depth eight. If starting in a padded layer, an inserted vertex is reached
in at most two steps, also when the incoming edge came from an inserted vertex. At an
inserted vertex the deficit is immediate. Thus from any start, allowing three first
choices, a ball of radius $h$ has size at most
\[
               4\cdot2^h(255/256)^{\lfloor(h-1)/8\rfloor}< m/100 .
\]
For the sum, use $3\cdot2^{j-1}(255/256)^{\lfloor(j-1)/8\rfloor}$ at positive length
$j$, and sum backwards with ratio at most $128/255$. The exponential factor is at
most $2^{-(L-14)/2048}$ and $(L-14)/2048>10\log_2 L+16$ from $2^{27}$ onwards. Hence
$11(2D+2^{h/2}+7)<m$ for ordinary links, including the link with two prescribed
pairs. Lemma~\ref{switches} gives at least $m!\exp(-O(m))$ choices per link,
absorbing those two pairs.

Choose the links successively and uniformly from their safe completions. In each
block after omitting the root there are at least $b-1$ ordinary layers. At least
$\lceil60\log m\rceil$ transitions are available, since $(42-60\log 2)L>3$.
Lemma~\ref{mix} with $(3,1.1)$ bounds failure per block by $3m^9(5/6)^{\lceil60\log
m\rceil}<3/m$. Since $B\le4L$, simultaneous success has probability above $1/2$. The
number of successful arrays of ordinary links is therefore at least half the product
of the per-link lower bounds, by bounding the maximum probability of any one history.

\subhead{The compatibility digraph}
During construction of the jump matching, take any safe partial matching satisfying
the block rule and pair all remaining vertices arbitrarily in reserve. Write its $J$
pairs as $(a_i,b_i)$, inserted left and right vertices. Let $F$ be the real graph so
far. For estimates only let $F^+$ contain the reserve edges as well. It is cubic
bipartite, possibly with parallel edges. No girth is assumed of $F^+$. Mark the
directed jump $b_i\to a_i$ by index $i$.

On the indices draw an arc $i\to j$ if the block rule permits $a_i b_j$ and there is
no path of length at most $h-3$ in $F$ between these endpoints \emph{starting and
ending with layer edges}. Self arcs can be included. They will never be used. The
test ignores an existing jump at either endpoint because it would be removed in an
exchange.

We will use the following two estimates. Every index has outdegree and indegree at
least $\eta J/2$. For every partition $X,Y$ of the indices with $|X|,|Y|\ge\eta J/8$,
there are at least $\eta^2J^2/16$ arcs from $X$ to $Y$.

\subhead{A bound for each row}
Discard destinations $b_j$ within distance $K+1$ of any ordinary layer in $F^+$.
There are at most $4wm\cdot3\cdot2^{K+1}<\delta J$ such indices. Call the remaining
destinations good, forming $G$. Away from ordinary layers, active and inserted
vertices, denoted $A,I$, have neighbour types $AAI,AII$, respectively. Distinguish an
internal $II$ edge $U$ from a jump $V$. In state order $AA,AI,IA,U,V$ the pairs of
successors are
\[
         (AA,AI),\quad(U,V),\quad(AA,AA),\quad(IA,V),\quad(IA,U).
\]
The stationary weights are $(2,1,1,1,1)/6$. If $M$ averages the two choices in each
row, direct multiplication gives
\[
 32M^5=\begin{pmatrix}
 13&5&6&4&4\\12&8&2&5&5\\10&2&8&6&6\\8&6&5&6&7\\8&6&5&7&6
 \end{pmatrix}.
\]
The column minima sum to $20$. Subtracting the common row mass shows that five steps
contract the range of any function by a factor at most $1/2$. Thus after $K$
transitions the probability of ending at a jump is at most $1/6+2^{-s}\le1/6+\delta$
from any state.

A suffix of $K$ transitions ending at a marked good jump never needs a transition at
an ordinary layer. At all transition vertices of the suffix the distance to $b_j$ is
at most $K$, so every such vertex is more than one step from any ordinary layer. The
bound just obtained therefore applies as an upper bound, dropping any branch at the
first transition vertex within one step of an ordinary layer. In particular for any
marked initial edge $i$,
\[
                  (P^r1_G)(i)\le1/6+\delta\quad (r\ge K),
\]
where indices stand for their marked edges. The same calculation bounds columns with
the roles of $a,b$ interchanged, reversing each walk and marking the forward jumps
instead.

A forbidden path of odd length $j$ in $F$ gives a nonbacktracking walk in $F^+$ from
marked edge $i$ to marked edge $i'$ in $j+1$ transitions. This is why the first and
last layer edges matter. There are exactly $2^{j+1}$ equally likely walks including
all possible destinations. For $j<h/2$ all these lengths together cost less than
$2^{h/2+2}<\delta J$. For longer lengths use
\[
 \sum_{j\text{ odd},\ 1\le j\le h-3}2^{j+1}<2^h/3 .
\]
The block rule costs $3J/B<\delta J$ per row or column. Hence at most
\[
                 3\delta J+(1+6\delta)D_0,
       \qquad D_0=2^h/18\le\frac{J}{(1-2\delta)(1+\eta)}
                       \le (1-3\eta/4)J                         \tag{8}\label{eq8}
\]
destinations are forbidden. The last inequality follows by multiplying by
$(1-2\delta)(1+\eta)$ and using $\eta\le1/8$. Since $9\delta<\eta/4$, this proves
both degree bounds.

\subhead{Across a cut}
Write $x=|X|/J,\ y=1-x$, $Z=X\cap G$. Discarding bad sources as well as bad
destinations costs at most $2\delta J^2$ pairs. For $j\ge h/2$, put $2k=j+1$. Then
$42/(k+1)\le 168/h\le\delta$. Using \eqref{eq6} and $|Z|\ge (x-\delta)J$,
\[
\begin{aligned}
 \langle 1_Z,P^{2k}1_{G\setminus Z}\rangle
 &\le |Z|\bigl(1/6+2\delta-|Z|/(3W)\bigr)\\
 &\le xJ(y/6+3\delta).
\end{aligned}
\]
Here $J/(3W)\ge(1-\delta)/6$ by \eqref{eq7}. We use the same good set on both sides
of this cut. The sum of the walk weights is at most $2^h/3=6D_0\le6J$. Thus the
$3\delta$ term costs at most $18\delta J^2$. Adding $2\delta J^2$ for the bad indices
and $\delta J^2$ each for short lengths and block restrictions gives at most
\[
             xyJ D_0+22\delta J^2
\]
forbidden pairs across the cut. Since $xy\ge\eta/10$, \eqref{eq8} leaves at least
$(3\eta^2/40-22\delta)J^2\ge\eta^2 J^2/16$ arcs, as claimed.

\subhead{Weighted exchanges}
Call two indices conflicting if any of their endpoints are within distance $h/2$ in
$F$, including equality. Each conflicts with at most $6\cdot2^{h/2}\le\delta^2 J$
indices. This uses $\delta L\ge512$, $h>L-2$ and \eqref{eq7}. The relation includes
self-conflict. Index all pairs by their left ends. We first give
an augmentation for an arbitrary unmatched left vertex $u$ tagged by an unused
right vertex $v$ satisfying $\operatorname{dist}_F(u,v)>h/2$. Pair $u,v$ at a
reserve index $p$ and complete the reserve pairing deterministically.
The matched left set need not be an initial interval.

Give each conflict-free directed cycle through $p$, starting there and of length
$r\ge2$, weight $J^{1-r}$. For some constants $R,\kappa>0$ depending only on $\eta$,
the cycles of length at most $R$ have total weight at least $\kappa$. Start with the outneighbours of $p$ not conflicting with it, at
least $\eta J/4$. Until the complement has size less than $\eta J/4$, add all outside
vertices with at least $\eta^2J/32$ predecessors in the current set, excluding
conflicts with $p$. At least $\eta^2 J/32$ outside vertices meet the predecessor
threshold by the cut inequality. Excluding conflicts with $p$ leaves at least $\eta^2
J/64$ new vertices per round. Thus $R=\lceil64/\eta^2\rceil+3$ suffices. At least
$\eta J/4$ reached vertices point back to $p$. For each such last vertex trace back
through strictly earlier rounds. Each noninitial vertex offers at least $\eta^2J/64$
predecessors even after excluding conflicts with all the at most $R$ vertices already
used, since $R\delta^2<\eta^2/64$. An initial vertex closes directly to $p$ in the
backwards search. Each selected vertex other than $p$ contributes a factor $1/J$ to
the weight. Thus the backwards tree has leaf mass at least
\[
                          \kappa=(\eta/4)(\eta^2/64)^R .
\]
Distinct branches specify distinct rooted directed cycles.

Use only the segment from $p$ to the next reserve index, possibly $p$ itself.
Remove real jumps at its internal indices and insert $a_i b_j$ for each step
$i\to j$. This matches one more left vertex, $u$. All insertions meet the block
rule. A short cycle using one new edge contradicts the arc test. With at least two
new edges, consider the intervening old paths. A path joining different indices has
length above $h/2$ by nonconflict. A path joining the ends of a removed real jump
has length at least $h-1$ by safety. The only other possibility is a path joining
$u,v$ if the segment returns to $p$, and this too has length above $h/2$ by the
tag condition. This proves safety.

\subhead{Inverse weight for a distant tag}
Fix the resulting matching, the cycle length $r\le R$, and the segment length $1\le
l\le r$. Guess its $l-1$ internal left ends in order in at most $J^{l-1}$ ways.
Reading partners in the result, starting at $u$, determines all the removed pairs,
the old partial matching, and the last newly used right end. If $l=r$, that right end
is the tag $b$ and the whole cycle is known. Otherwise guess $b$ in at most $J$ ways.
The old deterministic reserve completion now identifies the index at the end of the
segment. There are at most $J^{r-l-1}$ ways to name the remaining internal vertices
before returning to $p$. In either case the number of preimages including tags and
unused suffixes is at most $J^{r-1}$. Thus the incoming weight per result is at most
$R^2$ summed over the lengths.

\subhead{Separating the tag}
Now fix a safe partial jump matching on the first $i$ left vertices and let $a$
be the next. For \emph{every} unused right vertex $b$, pair $a,b$ in reserve at
index $p$ and complete the reserve deterministically. No distance assumption
is made on $a,b$. Choose an outneighbour $q$ of $p$ not conflicting with it,
giving each choice weight $1/J$. There are at least $\eta J/4$ choices.
Insert $a b_q$, first removing $a_q b_q$ if it was real. The arc test gives
safety, since any competing short path would start and end with layer edges.

If $q$ was in reserve we are done. Otherwise $a_q$ is now unmatched and
$b$ is still unused. They are more than $h/2$ apart in the new graph. Indeed a
path avoiding $a b_q$ has this property by nonconflict. A path using it must
first reach $a$ or $b_q$ from $a_q$. The first distance exceeds $h/2$ by
nonconflict, and the second is at least $h-1$ after removing the real jump.
Apply the distant-tag augmentation to $u=a_q,v=b$, recomputing the digraph in
this new state and multiplying the weights. This matches precisely the first
$i+1$ left vertices.

In the direct case the result determines the old matching by deleting the edge
at $a$. Guessing $b$ determines the reserve pairing and hence $q$, so the
incoming weight is at most one. In the other case guess $a_q$ in at most $J$
ways. The preceding inverse bound recovers the intermediate matching and tag
with total weight at most $R^2$ for each guess, before the factor $1/J$.
Moving the partner of $a$ back to $a_q$ recovers the original matching
uniquely. Thus the incoming weight is at most $1+R^2$ overall. Each source has
$J-i$ choices of tag, each contributing weight at least $\eta\kappa/4$.
Consequently the counts $A_i$ satisfy
\[
            A_{i+1}\ge (J-i)\frac{\eta\kappa}{4(1+R^2)}A_i .
\]
There are therefore at least $J!\exp(-O_\eta(J))$ choices of the jump matching per
ring.

\subhead{Counting both kinds of matching}
This completes the graphs of Theorem~\ref{explicit}(ii) by Lemma~\ref{junction} and
\sect{exact}. Now fix $c>8/9$ and choose a fixed $0<\eta\le1/8$ such that
$(8/9)(1+\eta)\le c$. For this fixed $\eta$, $w=\Theta_\eta(L)$, $d=\Theta_\eta(\log
L)$ and the four widths satisfy $m=\Theta_\eta(n/(L\log L))$. There are $O_\eta(L\log
L)$ layers, so decoding by Lemma~\ref{decode} costs $O_\eta(n)$ in the logarithm.

Each ring contributes $J=dwm$ jump pairs and $W-J$ ordinary pairs. All pools together
have size $S$. The four jump pools have linear size and sum to $n/4+O_\eta(n/d)$,
since $W-2J=(w+e)m$. Each ordinary link has logarithmic size
\[
       \log m=\log n-\log L-\log\log L+O_\eta(1).
\]
Adding the log factorials, only the ordinary pairs incur this loss, and $(n/d)(\log
L+\log\log L)=O_\eta(n)$. Consequently
\[
 \log\HH(n,g)\ge \tfrac n2\log n-
    \tfrac n4(\log\log n+\log\log\log n)-O_c(n).
\]
This proves Theorem~\ref{main}. The ratio $8/9$ comes from comparing $2^h/18$ with
$n/16$. The argument provides no extremal upper bound at either of the two constants
in that theorem.

\section{An explicit threshold at the smaller girths}\label{finite}
We prove Theorem~\ref{explicit}(i), assuming $L\ge64$ and $H\le L-2$. Here a two-pair
exchange suffices. The issue is to have strong enough walk estimates already at
$L=64$.

\subhead{Girths four through seven}
Use only ordinary layers. Take $T=\lceil200L\rceil$ layers in three rings and $T+1$
in the fourth, with threshold $h=8$. Start each width at $2^{18}$. The remainder
$S-2^{18}(4T+1)$ exceeds $T(T+1)$ at $L=64$ and thereafter by exponential growth.
Represent this remainder as $xT+y(T+1)$ with $x,y\ge0$ by choosing $y$ modulo $T$ in
$[0,T-1]$. Add $x,y$ to one width of each type. Lemma~\ref{switches} applies with
$D=3\cdot2^8$, and \eqref{eq2} is at most $1.1/m$ after six exposures on an
unprescribed link. Split the nonroot layers into two nearly equal strips. Each has at
least $\lceil60\log m\rceil$ internal transitions. By Lemma~\ref{mix} we can make
both universal. Lemma~\ref{ring} and \sect{exact} finish these cases.

\subhead{Orders for $g\ge8$}
Set $h=\max(62,H)$ and $b=\lceil42L\rceil$. Thus $h+2\le L$ and $b\ge2688$. Take
$u=28b+s$, $v=u+1$, choosing $s\in\{0,1,2,3\}$ with $11\nmid u$, $3\nmid v$. At most
three choices are ruled out. Use two rings with $d=4$ and $u$ units, two with $d=5$
and $v$ units. In each ring split the units into 28 consecutive blocks of $b$ or
$b+1$ units. If the number of units is $w$, its full order is $2tm$ where
$t=(2d+1)w$. The coefficients $A=9u$ and $C=11v$ are coprime. There are no extra
ordinary layers. Use the padded planting rule of \sect{exact}. With the rounding of
\sect{pads} we have
\[
        n=4+2\sum tm,\qquad
        n>m\ge \frac{.99n}{8t}\ge
        M_d(h):=\frac{.99\,2^{h+2}}{8(2d+1)28(42(h+2)+2)}.       \tag{9}\label{eq9}
\]
Indeed $t,C\le13000L$ and $8(13000L)(13000L+2)<.01\,2^L$ from 64 onwards, covering
all roundings. The final inequality uses monotonicity of $2^L/(42L+2)$. In particular
all widths exceed $10^{12}$ and $m>2h$.

\subhead{Ordinary links}
For the ordinary link distance test we prove
\[
                 11(2D+2^{h/2}+7)< M_d(h).                       \tag{10}\label{eq10}
\]
This suffices for safety and for the $1.1/m$ conditional probability bound through
six exposures on every unprescribed link. As before, after omitting the root, $b-1$
ordinary layers suffice to give $\lceil60\log m\rceil$ transitions, since $(42-60\log
2)64>3$. Apply Lemma~\ref{mix} to the 28 blocks. The total failure probability is at
most $84/10^{12}$ per ring.

For an upper bound complete all ordinary links arbitrarily, still leaving out jumps.
Use an infinite layer coordinate with period $d+1$ for the types. A walk of length at
most $h$ cannot go around the ring since there are $(d+1)w>2h+2$ layers. Start at $L$
in layer $i$, take a layer edge and count paths ending via a layer edge at type $R$
in layer $i+1$, at lengths 1 through $h-3$. The reverse test has the same bounds by
reversing the layer coordinate and interchanging colours. Suppressing indices leaves
these neighbour multisets, with the subscript now denoting layer.
\[
\begin{array}{c|c|c}
      &\text{ordinary}&\text{padded}\\ \hline
 L_i&R_i,R_i,R_{i+1}&R_i,r_i,R_{i+1}\\
 R_i&L_i,L_i,L_{i-1}&L_i,l_i,L_{i-1}\\
 l_i& &R_i,r_i\\
 r_i& &L_i,l_i
\end{array}
\]
Let $F_1(a,z)$ count occurrences of $z$ among the first two entries at the starting
type $a$ (zero at other starts). For each occurrence of $c$ among the neighbours of
$z$ with \emph{one} occurrence of $a$ erased, add $F_j(a,z)$ to $F_{j+1}(z,c)$. These
are exact counts of walks by type, even when two internal neighbours have the same
type. Sum the stated hits and maximise over $0\le i\le d$ for $D$.

For even $62\le h\le88$ the largest ratio of the left side of \eqref{eq10} to the
right is below $.924$, at $62$. At $90$ and $92$ count \emph{all} destinations and
last edges, maximising the total per start. The ratio is below $.317$ for both. These
finite arithmetic comparisons use the recurrence above, reproduced in
\texttt{bounds.py}.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$d$ & Hits at $62$ & All at $90$ & All at $92$\\
\midrule
4 & 140220152016 & 9040096832005827410 & 23803103304836864510\\
5 & 109865355396 & 5529129092083093678 & 14372451192242747602\\
\bottomrule
\end{tabular}
\end{center}
From any directed edge there are at most 14 continuations of four steps by the same
table (start with value one on every directed type and apply the continuation sum
four times). Hence the total through length $h+1$ is bounded by 14 times the total
through length $h-3$ plus at most $2+4+8+16=30$. This is at most 15 times the latter
for $h\ge90$. The other terms on the left of \eqref{eq10} increase by factors at most
four. Since $M_d(h+4)/M_d(h)>15$ for $h\ge90$, induction from 90 and 92 finishes
\eqref{eq10}.

\subhead{Jumps}
Each side of the jump pool has $J=dwm$ vertices. The block restriction forbids at
most $f=3d(b+1)m$ partners per endpoint in Lemma~\ref{switches}. We have
\[
 J-6d(b+1)m
 \ge \frac{.99\,d}{2(2d+1)}
       \left(1-\frac{6(b+1)}{28b}\right)2^h > .172\,2^h .      \tag{11}\label{eq11}
\]
Here $n\ge 4\cdot 2^h$ and $b\ge 2688$.

We need a small saving over counting the whole opposite-colour ball. At any current
directed edge, among the at most $2^{12}$ nonbacktracking continuations of length 12,
at most $.51\cdot 2^{12}$ end at an inserted vertex. To check this, use the table
above modulo $d+1$, now adding a third slot at each lower-case vertex for a jump to
the opposite lower-case letter at an arbitrary padded residue. A state consists of
the current type and incoming slot. Start with score one for lower-case types and
zero otherwise. In each round sum the scores after following the two other slots. On
following a jump take the \emph{maximum} score at the other end over padded residues,
with incoming slot three. Missing jumps can only lower the count. Parallel internal
slots on an ordinary layer are interchangeable by induction. After twelve rounds the
maximum is 2051 for $d=4$, 2079 for $d=5$, both below $.51\cdot4096$. This bound
holds even for arbitrary history-dependent jump destinations.

From either unmatched starting point there are at most $2^j$ walks at positive length
$j$. Apply the last twelve steps estimate for $j\ge13$, allowing $2^{13}$ for all
shorter walks. Thus
\[
 D\le 2^{13}+.51\sum_{j\text{ odd},\ 1\le j\le h-3}2^j
     <2^{13}+.51\,2^h/6 .
\]
Consequently $2D+2^{h/2}$ is below $.171\,2^h$ even at $h=62$. By \eqref{eq11} there
is always an exchange. The completed matching preserves girth safety and satisfies
the block restriction. Lemma~\ref{junction} and \sect{exact} give
Theorem~\ref{explicit}(i).

\section*{Verification and provenance}
The code replays the integer recurrences in \sect{finite} and tests small
instances. Lean lemmas treat the reduced connectivity problem at a padded
deletion, the five-state calculation, the operator inequality and its directed-edge
cut consequence, a version of the weighted cycle count with integer parameters, the
inverse count for exchanges and several rotation bounds. The hypotheses connecting
these lemmas to the constructed graphs remain part of the written proofs. Neither
theorem has been formalised end to end.

The four-piece assembly and ordinary ring argument adapt this project's earlier work
\cite{grenfell}. Under Mack Grenfell's direction,
OpenAI Codex generated the constructions, proofs, code and manuscript. Reviews of the
earlier construction used Claude Fable, Claude Opus and Gemini Neon. Separate Codex
agents critiqued the routing, multiplicities and numerical estimates. The longer runs
of padded layers in \sect{long} came from that review. A further Codex review caught a short cycle in an earlier exchange argument, leading to the preliminary separation of the tag. No independent human
verification is claimed.

\end{document}